\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=0.86in,vmargin=0.83in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A cyclic pair coloring for every linear space on thirteen points},pdfauthor={Sarvesh Kapre}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\begin{center}
{\LARGE\bfseries A cyclic pair coloring for every\\[2pt]linear space on thirteen points\par}
\vspace{7pt}
Sarvesh Kapre \quad December 15, 2026
\end{center}

\begin{abstract}
For every pairwise balanced design on thirteen points we find a numbering
by residues modulo thirteen for which the following prescription works.
Give every block of size two the sum of its point labels. The larger blocks
can then be colored with the same thirteen colors, with distinct colors at
every point. This proves the thirteen-point case of the
Erd\H os--Faber--Lov\'asz conjecture by finite computation.
The calculation checks a positive coloring on each of
$8\,764\,098\,353$ isomorphism representatives, including the single line.
As a second test of coverage it compares labeled extension and deletion
counts in every occupied cell of a two-parameter table. A Lean development
proves that the specified census conditions imply the hypergraph and
clique statements. The enumeration and witness checks run outside Lean.
\end{abstract}

\section{The finite result}

Let $X$ have thirteen points. A linear hypergraph is a family of distinct
subsets of $X$ in which two distinct members have at most one common
point. An edge coloring is proper if intersecting members have different
colors. We call a family of subsets of size at least two in which every
point pair occurs exactly once a \emph{design}. We allow the single
block $X$. A block of size at least three is called large.

\begin{theorem}\label{thm:cyclic}
Every design on $X$ has a proper edge coloring by $\mathbb Z/13\mathbb Z$
and a bijection $\lambda\colon X\to\mathbb Z/13\mathbb Z$ such that
\[
            c(\{u,v\})=\lambda(u)+\lambda(v)
\]
whenever $\{u,v\}$ is a block.
\end{theorem}

Here one may choose the labeling after seeing the design. For example,
suppose the only large block is $\{0,1,2\}$ in the usual labeling.
Color it $2$. At point $1$ the unique partner giving sum $2$
would be itself. At points $0$ and $2$ the corresponding pair is inside
the triple, so it is absent. Thus the triple can use this color at all
three points. In contrast, the labels $0,1,3$ on a single triple give
no common free color. The possible colors at its three points are
respectively $\{0,1,3\}$, $\{1,2,4\}$ and $\{3,4,6\}$.
The freedom to change the labeling matters.

\begin{corollary}\label{cor:forms}
Every linear hypergraph on thirteen points is properly edge colorable with
thirteen colors. A union of thirteen cliques of order thirteen meeting
pairwise in at most one vertex has chromatic number thirteen.
\end{corollary}
\begin{proof}
Temporarily omit edges of size below two. Add every missing pair as
an edge. This gives a design, whose coloring restricts to the original
edges of size at least two. At most twelve of those meet a given point,
since they need distinct other points. Restore each singleton using a
spare color there. An empty edge is unconstrained.

For the clique form, index the cliques by $X$. Every vertex in at least
two cliques gives an edge consisting of their indices. These edges are
distinct and linear, since a pair of indices can occur at most once.
Color the corresponding vertices by the edge coloring. Finish each clique
with its remaining colors, which is possible independently because the
remaining vertices each belong to only one clique. One clique already
requires thirteen colors.
\end{proof}

\paragraph{Context.}
Kang, Kelly, K\"uhn, Methuku and Osthus \cite{KKKMO} proved the assertion
for all sufficiently large orders. Kirchweger, Peitl and Szeider
\cite{KPS} verified it through order twelve. At order thirteen their
SAT analysis of the reduced problem covers block counts $13$ to $32$
and $55$ to $78$. The 3-uniform result through fourteen in
\cite{small} concerns a different restriction. Even when all our large
blocks are triples, the remaining two-point blocks must also be colored.
Theorem \ref{thm:cyclic} treats order thirteen only. We do not infer
a result at any larger order.

\section{Which families and colorings are checked?}

Write $A$ for the set of large blocks. The only restriction on $A$,
besides block size, is linearity. It determines the design by adding
every uncovered pair. Put $t=|A|$ and let $m$ be the total block count.
The disjoint sets of covered pairs give
\[
  t\le 26,\qquad
  m=78-\sum_{B\in A}\left(\binom{|B|}{2}-1\right).
                                                       \tag{1}
\]
For $v\in X$ let $D(v)$ consist of the other points lying with $v$
in a large block. For a fixed labeling define
\[
   L(v)=\lambda(v)+\lambda\bigl(\{v\}\cup D(v)\bigr),
   \qquad L(B)=\bigcap_{v\in B} L(v).
\]
Here addition to a set means translation modulo thirteen.
The colors already used by pairs at $v$ are all distinct by cancellation.
They omit precisely $L(v)$ since their second arguments run through
$X\setminus(\{v\}\cup D(v))$. It suffices to assign to every large block
$B$ a color from $L(B)$ so that intersecting large blocks receive
different colors.

\paragraph{Finding and verifying a witness.}
In each trial compute these lists with thirteen-bit masks. Visit
the blocks with singleton lists first, then the remaining blocks, in
stored order within each group. Choose the least color still available
at all points of the block. If a choice fails, change the labeling and
start again. The identity labeling comes first. A fixed sequence of
permutations, specified by \texttt{initialize} and \texttt{certify}
in the source, makes every trial reproducible. No inference is drawn
from failure. Exhaustion of the trial limit would abort the calculation.

For each success the routine \texttt{proper} checks the labeling is
a permutation and reads the large blocks and proposed colors afresh.
It reconstructs covered pairs, checks that no pair is repeated and
checks every incidence for color conflicts. It then visits all remaining
pairs individually, computes the prescribed sums and checks both endpoints.
It also checks (1). This routine does not use the lists or the success
criterion of the search. A design contributes to the census only after
this direct test. Relabeling transports a witness to every copy.

\section{One representative per isomorphism class}

Use bit masks for blocks. A family is stored by decreasing block size.
The construction adds a block compatible with all previous ones, of size
at most the current minimum. A deletion therefore removes any block of
minimum size. We specify a preferred orbit of deletions in the manner of
canonical construction paths \cite{McKay}.

\paragraph{Canonical form and automorphism order.}
Start the points in one ordered cell. When a block is marked, put its
points in a second, last cell. Repeatedly refine the cells by signatures
computed from the current partition. For each block encode the histogram
of its point cells in base sixteen, apply a fixed unsigned mixing
function and sum the resulting words at each incident point. Order the
subcells within each old cell by these values. These operations commute
with isomorphisms. A collision of two signatures can delay a split.

At stability, call points with equal incidence columns twins.
Choose the first smallest cell containing non-twins and individualize
each of its possible first points in turn. Repeat refinement.
A node in which every cell consists of twins is terminal. Label points
in cell order. Sort the resulting blocks by decreasing size and then by
increasing mask. Use the lexicographically least full list over the
terminal labelings. In a marked family the last $|B|$ points determine
the mark $B$. All marked comparisons use marks of equal size. Equality
of lists therefore certifies an isomorphism, including the mark when
present. Conversely isomorphic inputs have corresponding trees and
the same minimum.

The number of labelings producing the minimum equals the automorphism
order. In the unpruned tree two distinct choices of first point give
disjoint sets of labelings. All labelings giving one minimum differ
by automorphisms and the set of explored labelings is closed under
automorphisms. The implementation combines equivalent choices among
twins with the corresponding multiplicity, and multiplies by the
factorials of terminal cell sizes. If a preliminary invariant already
distinguishes every point, the automorphism group is trivial.

\paragraph{Selecting the last block.}
Write $d_v$ for the number of large blocks containing $v$. Among the
minimum-size blocks of the child first maximize
\[
                         S(B)=\sum_{v\in B}16^{d_v}.
\]
Since $d_v\le6$, this compares degree histograms. Up to and including
layer eight retain all ties and coalesce the children by their full
canonical forms. Beginning with layer nine, break ties by maximizing a
second invariant, then the full marked canonical form. The second
invariant sums point signatures on the block after two rounds of
incidence refinement starting with $16^{d_v}$, as in \texttt{Traits}.
The final maximizing marks constitute one orbit under the child's
automorphisms. A hash alone never certifies an isomorphism.

In the latter layers we also retain only one member of each orbit of
new blocks under the parent's automorphisms. For a rigid parent this is
automatic. Otherwise take initial segments within each class of twins.
If any non-twin of the same invariant value as a selected point lies
outside the candidate block, compare the full marked child with earlier
candidates having the same sum of parent signatures. An isomorphism of marked children carries their parents into one
another by deletion. Indeed, consider two different normalized candidates $B,B'$
related by a parent automorphism $\pi$ with $\pi(B)=B'$.
The automorphism permutes whole twin classes. Some class $C$ has
$|C\cap B'|>|C\cap B|$, since the candidates are normalized and
have equal sizes. So a point from a different class in $B$ maps to
$C\setminus B$. Applying the same reasoning to $\pi^{-1}$ shows that
the expensive test is triggered for both candidates.

Every class has a parent by deletion of a preferred mark. Inductively
the parent occurs, and the corresponding augmentation survives for a
representative of its orbit. Conversely isomorphic retained children
have marks in corresponding preferred orbits, so an isomorphism can
be chosen to preserve the marks. Their parents coincide up to isomorphism
and the sibling test removes any duplicate. In the early layers the
full canonical list already ensures uniqueness.

\paragraph{Generating the candidates.}
Compatible blocks are the cliques in the graph of uncovered pairs.
Generate them in increasing point order by intersecting the remaining
candidate points with uncovered neighborhoods after each choice.
The permitted sizes range from three to the current minimum, or
thirteen for the empty family. For triples after layer eight one can
test the first invariant particularly cheaply. In the parent put
$w_i=16^{d_i}$, let $G$ be the largest old triple score, and put
\[
       C_i=\max_{A\ni i,\ |A|=3}\bigl(S(A)+15w_i\bigr)
\]
with empty maxima zero. A proposed triple $B$ receives the score
$16\sum_{i\in B} w_i$. The largest old triple score after insertion
is exactly $\max(\{G\}\cup\{C_i:i\in B\})$, since no old triple meets
$B$ twice. A tie triggers the further invariant comparisons.
Larger blocks are handled by evaluating the scores directly.

\section{A second coverage test by counting labeled flags}

There is a way to detect lost classes without relying on the preferred
deletion choice. A flag consists of a labeled family and a child
obtained by adding an eligible block. Equivalently, it consists of
a child and the choice of any minimum-size block to delete. Let
\[
  W(A)=13!/|\operatorname{Aut}(A)|,\quad
  d(A)=\#\{\text{minimum-size blocks in }A\}.
\]
Let $e_m(A)$ count \emph{all} compatible additions of permitted size
that leave $m$ blocks after completion. Count these additions before
the preference and sibling tests. If $\mathcal R_{t,m}$ is the set
of retained representatives in a cell and $\mathcal R_t$ the union
of its row, check for every $t\ge1$ and every $m$ that
\[
     \sum_{A\in\mathcal R_{t-1}}W(A)e_m(A)
       =\sum_{B\in\mathcal R_{t,m}} W(B)d(B).                  \tag{2}
\]
Both sides count labeled objects. In particular the left side does
not divide the additions into orbits.

\begin{lemma}\label{lem:flags}
Suppose the retained families are admissible and pairwise
nonisomorphic, the empty family is present, the weights and incident
flag counts are exact, and (2) holds. Then every design is represented.
\end{lemma}
\begin{proof}
Induct on $t$. With the preceding layer complete, the left side is
the number of all incoming flags in the cell. The right side counts
a subset of those flags without multiplicity, by orbit--stabilizer
and invariance of the counts under renaming. Every child has at
least one minimum-size block. An omitted class would therefore force
a strict inequality.
\end{proof}

This test still needs correct automorphism orders and no duplicate
representatives. The extension counts also share the candidate generation
code with the census. It checks the effect of the rejection rules by a
different identity. As a separate control on the symmetry calculations,
a program on at most eight points always takes the first uncovered pair
and branches over every compatible block containing it, including the
pair itself. This enumerates labeled designs exactly once. With $n=8$
it obtains $433\,039$ designs in $69$ classes. On every order through
eight, every class frequency agrees with the weight predicted from
its automorphism order, adjusting for unused points.

\section{Results}
The following are all the layer counts. Each entry counts designs
up to permutation of the points.
\[
\begin{array}{r|r@{\qquad}r|r@{\qquad}r|r}
 t & \text{designs}&t & \text{designs}&t&\text{designs}\\ \hline
0&1&9&7\,737\,458&18&455\,151\,192\\
1&11&10&40\,636\,744&19&134\,908\,188\\
2&45&11&161\,489\,791&20&26\,262\,599\\
3&149&12&477\,279\,238&21&3\,198\,536\\
4&572&13&1\,042\,848\,727&22&233\,079\\
5&3\,004&14&1\,678\,951\,852&23&9\,942\\
6&19\,926&15&1\,982\,300\,629&24&267\\
7&152\,254&16&1\,702\,329\,086&25&10\\
8&1\,165\,667&17&1\,049\,419\,384&26&2
\end{array}
\]
Their sum is $8\,764\,098\,353$. Each representative passed the direct coloring check.
The algorithm made $15\,364\,492\,590$ trials altogether. The largest number of trials
for a single representative was $562$. There were $482$ occupied
$(t,m)$ cells. The two sides of (2) agree in each cell, with a total
of $720\,901\,032\,573\,643\,213\,813$ labeled flags on each side. These checks and the construction
above give Theorem \ref{thm:cyclic}.

\paragraph{Comparisons with earlier subcases.}
There are $1\,078\,588$ representatives with $t\le7$ or with $t=8$
and $33\le m\le54$. At $m=53$ there are $16\,932\,272$ in total.
Of these $196\,991$ have $t\le8$ and $188\,444$ have $t=9$.
The remaining $16\,546\,837$ have one four-point block and ten triples.
A previous count of $173\,372\,711$ compatible extensions from
$3\,165\,219$ parents in this last case counted repeated isomorphism
classes. At $m=52$ there are $48\,917\,119$ in total. Exactly $7\,757\,524$
have two four-point blocks and eight triples, and $41\,023\,224$ have
thirteen triples. These comparisons do not enter the generation rules.

\paragraph{Labeled enumeration.}
Let $U_p$ and $V_p$ denote the unlabeled and labeled totals on thirteen
points whose large blocks use exactly $p$ points. Choosing the $p$-point
support shows that the labeled total on $n\le13$ points is
\[
          \sum_{p=0}^n\binom np\,\frac{V_p}{\binom{13}p}.
\]
The corresponding unlabeled total is $\sum_{p\le n}U_p$, since all
extra points lie outside every large block. The summands use the
convention that every remaining pair is filled in. We obtain
\[
\begin{array}{c|r|r}
 n&\text{unlabeled}&\text{labeled}\\ \hline
9&384&50\,166\,354\\
10&5\,250&13\,480\,967\,630\\
11&232\,929&8\,666\,190\,123\,746\\
12&28\,872\,973&13\,695\,169\,681\,145\,383\\
13&8\,764\,098\,353&54\,512\,038\,382\,322\,475\,838
\end{array}
\]
The labeled counts through ten agree with A056642 \cite{OEIS}.
The nontrivial designs for $n\ge3$ are the simple rank-three matroids
on $n$ points, by taking the lines as rank-two flats. In the other
direction the bases are the noncollinear triples. For basis exchange,
given a pair left after removing one point of a basis, some point of
the other basis lies outside the unique line through that pair.
Thus the unlabeled totals agree with the rank-three row of Mousa's
Table 2 \cite{Mousa} after adding the single line at each order.
This gives an external comparison for the class count.

\section{A separate count by adding two points}

The large labeled totals allow a check that avoids automorphism
orders, canonical deletion and the generation of thirteen-point
representatives. It uses a relation between consecutive orders.

Fix a design $D$ on $X$, now of arbitrary finite size. A matching
in $D$ is a collection of pairwise disjoint blocks, including the
possibility of the empty collection. For $S\subseteq X$ use only
blocks entirely in $S$ and define
\[
 M(S)=\#\{\text{matchings}\},\qquad
 E(S)=\sum_{\mathcal A\text{ a perfect matching of }S}(-1)^{|\mathcal A|}.
\]
Use $M(\varnothing)=E(\varnothing)=1$. Put
\[
          P(S)=\sum_{T\subseteq S} E(T)M(S\setminus T)^2 .
\]

\begin{proposition}
The number of extensions of $D$ by one specified new point is $M(X)$.
The number by two specified distinct new points is
\[
       P(X)+\sum_{v\in X} P(X\setminus\{v\})
           +\sum_{B\in D}P(X\setminus B).                     \tag{3}
\]
Restriction deletes the added points and discards blocks of size below two.
\end{proposition}
\begin{proof}
A single point is attached to the blocks of a matching. All points
left out of those blocks are paired individually with the new point.
The matching is forced by the extension.

For two new points, consider their common block. Its old part $U$
is empty, a singleton or one whole block of $D$. Each new point
can also join a matching of old blocks contained in $X\setminus U$.
The two matchings may meet in points, but may not share a block.
Conversely, given this data, include the common block, enlarge the
chosen old blocks and complete all missing pairs. This recovers the
extension uniquely. In particular, blocks incident with $U$ but
not contained in it remain unchanged.

For $S=X\setminus U$, count ordered pairs of matchings by inclusion
and exclusion on blocks common to both. A set of required common
blocks must itself be a matching. If its union is $T$, the two
remaining matchings have $M(S\setminus T)^2$ choices. Summing the
signs of the required matchings gives $E(T)$, proving (3).
\end{proof}

For nonempty $S$ take its first point $v$. Compute $M(S)$ by adding
$M(S\setminus\{v\})$ to the sum of $M(S\setminus B)$ over blocks
$B\subseteq S$ containing $v$. For $E(S)$ take the negative of the
corresponding block sum, with no term for a free point. Thus (3)
needs only subset tables on the original point set.

The separate program \texttt{addpoints.cpp} starts at order zero
and constructs designs through eleven by adding one point at a time.
It groups them by an explicit search for a bijection preserving
collinear triples in both directions. The point signatures only
filter this search. Give the empty design mass one. For every matching
add the entire parent mass to its child's class. This counts labeled
objects because every labeled child restricts uniquely, and isomorphic
parents have matching extensions in bijection. At every order compare
these totals with the one- and two-point formulas whenever both
are available. Applying (3) to the $232\,929$ classes at order eleven
gives $54\,512\,038\,382\,322\,475\,838$ at thirteen, in agreement
with the orbit weights above. This independent computation counts
designs. It does not check the coloring witnesses.

For the auxiliary arithmetic, mapping every block to its first two
points injects its matchings into ordinary graph matchings. Thus
$M(S)\le35\,696$ through eleven points and $|E(S)|\le M(S)$.
Summing at most $2^{11}$ signed terms of absolute value at most
$35\,696^3$ is safe in signed 64-bit arithmetic. Each resulting $P$
is at most $35\,696^2$. The labeled totals use 128-bit arithmetic.

\section{Verification boundary}

The \href{https://github.com/sarveshkapre/discoveries/tree/ab734e69f86c7f07f2a6d3963dc36871cec6a238/solves/efl-thirteen-points}{proof package} contains the generator, a replay
driver, checksums of the prefix and every shard, the unrounded tables,
negative tests, the Lean files and replay instructions. The prefix lists
all $1\,165\,667$ representatives with eight large blocks, in canonical
order. To divide the work, assign line $i$ (numbering from zero) to
shard $i\bmod 512$. All descendants after this point are generated inside
the corresponding shard. A full rerun checks the raw file digests,
recomputes the tables and compares them with the published values.
It reconstructs the witnesses on demand.
The checksums serve to detect differences on replay. They do not by
themselves prove any combinatorial claim.

The implementation uses C++17 with 128-bit unsigned arithmetic for
the mass counters. Each weight is at most $13!$. There are fewer
than $2^{34}$ representatives, each with fewer than $2^{13}$ possible
large-block extensions, so these sums are below $2^{80}$. The factor
$16^{d_i}$ has $d_i\le6$ since every large incidence uses at least two
distinct other points. Unsigned wraparound is intentional in the
signature and permutation functions. Python uses unbounded integers
for the final additions and checks.

\paragraph{What Lean proves.}
Ten modules use \texttt{Fin 13} for points and colors.
They formalize pair completion, the singleton extension, cyclic
availability and coloring, the pair count, transport under renaming,
Lemma \ref{lem:flags} and the transfer to cliques. The final statements
\texttt{Thirteen.weighted\_color} and
\texttt{Thirteen.weighted\_cliques} assume a finite set of representatives
with disjoint isomorphism classes, containing the empty family, with
equal weighted flag totals between successive layers and a compatible
color witness per representative. The cell equalities imply the required
layer equalities by summation. These hypotheses are supplied by the
mathematical argument and the external computation. The files do not
assert an unconditional kernel-checked enumeration.
Two further modules prove the signed count
\texttt{PointExtension.matching\_pairs} for an arbitrary finite
family of nonempty blocks. The extension correspondence and the
second program are separate from that formal identity.

\paragraph{History and assistance.}
The July investigation treated the sparse part, the $53$-block case
and one profile at $52$ blocks. This revision replaces those partial
enumerations with a single full calculation. The earlier study used AI assistance.
OpenAI Codex developed the new enumeration,
checks and formalization and assisted with the mathematical argument
and writing. This is an author preprint.


\begin{thebibliography}{9}
\bibitem{KKKMO}
D. Y. Kang, T. Kelly, D. K\"uhn, A. Methuku and D. Osthus.
\href{https://doi.org/10.4007/annals.2023.198.2.2}{A proof of the
Erd\H os--Faber--Lov\'asz conjecture}. Annals of Mathematics
198 (2023), 537--618.
\bibitem{KPS}
M. Kirchweger, T. Peitl and S. Szeider.
\href{https://doi.org/10.4230/LIPIcs.SAT.2023.13}{A SAT solver's opinion
on the Erd\H os--Faber--Lov\'asz conjecture}. SAT 2023, article 13.
\bibitem{small}
Math Discoveries.
\href{https://mathdiscoveries.org/results/erdos-faber-lovasz-small-n}{All-rank
minimum-size bounds, 3-uniform cases through $n=14$, and single-block
extremality for Erd\H os--Faber--Lov\'asz}. Edition 7, December 13, 2026.
\bibitem{McKay}
B. D. McKay.
\href{https://doi.org/10.1006/jagm.1997.0898}{Isomorph-free exhaustive
generation}. Journal of Algorithms 26 (1998), 306--324.
\bibitem{Mousa}
G. Mousa.
\href{https://arxiv.org/abs/2612.14521}{Generation of matroids with
ten elements}. Appendix A, Table 2, 2026.
\bibitem{OEIS}
OEIS Foundation Inc. The On-Line Encyclopedia of Integer Sequences.
\href{https://oeis.org/A001200}{A001200} and
\href{https://oeis.org/A056642}{A056642}. Accessed December 15, 2026.
\end{thebibliography}
\end{document}